\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=21mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\N}{\operatorname N}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\eps}{\varepsilon}
\makeatletter
\def\@maketitle{\begin{center}{\Large\@title\par}\vskip.7em
  {\normalsize\@author\par}\vskip.3em{\small\@date\par}\end{center}\vskip.5em}
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-1.6ex plus -.3ex minus -.2ex}{.7ex plus .2ex}{\normalfont\large\bfseries}}
\makeatother
\title{Unitary character moments and a zero-free half-plane\\
for unitary Weil $L$-functions}
\author{Zhongpai Gao}
\date{11 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We extend Liu's moment estimate for ordinary ideal-character sums to
two independent fixed unitary twists, preserving the full length range
of the finite-order theorem. The proof keeps the two character
coefficients separate through the Gauss transformations and controls
exceptional terms by the poles of their Mellin transforms. The case
of two equal twists strengthens the fourth moment used in zero
detection. Using the analytic results of Hu and Liu specified below,
we obtain the zero-free half-plane
$\re s>(777-\sqrt{1081})/852=0.8733819666\ldots$ for every unitary
Hecke $L$-function over every number field, including characters of
infinite order. This extends the known finite-order bound to the full
unitary family. Unitary induction gives the same half-plane for
finite-dimensional continuous unitary Weil representations, with the
norm-character poles counted exactly.
\end{abstract}

\section{The result and the character-moment estimate}

The cubic-theta method introduced by OpenAI~\cite{OpenAI} relates
zeros of a Hecke $L$-function to estimates for character sums.
Its zero-detection argument uses both an
ordinary character sum and an inverse sum with M\"obius coefficients.
Improving the ordinary fourth moment strengthens the resulting count
of possible zeros. For a unitary character of infinite order, however,
the ordinary sum has a fixed unitary twist which is absent from a
finite-order moment theorem.

We prove that the ordinary moment induction permits two independent
fixed unitary twists. The main point is to retain their values on the
two ordered ideal factors. A common-divisor extraction then has an
exact formula, with the same total length and divisor estimates as in
the finite-order argument. The exceptional terms produced by the
transformations involve fixed Hecke characters. When one of these is
not a norm character, its Mellin integral has no pole. This supplies
the exceptional estimate needed to continue the induction.

Hu~\cite{Hu} proves the common bound $7/8$ for unitary Hecke characters
over all number fields and then for unitary Weil representations.
Liu~\cite{Liu} proves the stronger bound
\[
 \theta_*:=\frac{777-\sqrt{1081}}{852}
          =0.873381966613207519929\ldots
\]
for finite-order Hecke characters. Our moment extension supplies the
ordinary denominator estimate needed to use this comparison for
arbitrary unitary characters. The algebraic value $\theta_*$ and its
finite-order comparison are due to Liu and the preceding Dirichlet
work cited there; our contribution is the unitary moment extension
and its application to the larger family.

The argument has three steps. A hypothetical zero first forces a large
detecting character sum. The new fourth moment bounds the number of
parameters for which this can happen. An estimate for the finite-order
numerator in the theta identity then gives a contradiction. Section~2
proves the moment extension, Section~3 applies the comparison, and
Section~4 passes from Hecke characters to Weil representations.

\begin{theorem}\label{thm:main}
Assume the analytic inputs specified below. For every number field $K$
and every finite-dimensional continuous unitary representation $r$ of
the global Weil group $W_K$, $L_K(s,r)$ has no zero in
\[
                         \re s>\theta_*.
\]
Its only poles there are at $1+it$, of multiplicity
\[
 m_t(r)=\dim_{\mathbb C}\operatorname{Hom}_{W_K}(\nu_{K,t},r),
\]
where the norm character is normalized by
$L_K(s,\nu_{K,t})=\zeta_K(s-it)$. The conclusion is unchanged on
omitting Euler factors at finitely many primes.
\end{theorem}

Write H for Hu~\cite{Hu}, L for Liu~\cite{Liu}, and N for the earlier
number-field estimates~\cite{NF}. The analytic inputs are the fixed-type
Hecke transformations, inverse moments, zero-prime fourth moments and
theta comparison in H, Sections~2--8; the finite-order estimates,
selected operator, ordinary sixth-power restoration and complete Gauss
estimates in L, Sections~2--4; the finite-order approximate functional
equation in L, Section~5; and the local correction estimates of N,
Lemma~13.10 and the direct norm estimate of N, Proposition~13.4.
We use the explicit scalar comparison of L, Section~6,
and its phase-uniform principal Euler-product estimate in Section~7.
H, Sections~9.1--9.2 supply unitary induction and pole counting.
The new mixed moment is proved below from these stated inputs.

The numerical half-plane is common to all fields and characters.
The constants in intermediate estimates may depend on the field,
fixed characters and infinity types. Every assertion includes all
heights. Throughout the proof, characters keep their zero values at
nonunits, and a finite character of growing conductor remains in the
moving character rather than in a fixed coefficient group.

\section{A mixed moment for two unitary characters}\label{sec:mixed}

An ordinary sum here is a smooth sum over all integral ideals, rather
than a sum restricted to prime ideals. Its two factors may carry
independent fixed unitary characters. Two equal characters give the
fourth moment needed for the detecting sum; two different characters
also permit joint estimates for a numerator and a detecting sum.

Work over a number field $F$ containing the twelfth roots of unity,
and fix a finite set $S$ containing the bad places and ramification
of the fixed arithmetic data. In particular, the two fixed unitary
characters introduced below are unramified outside $S$; the conductor
of the varying character need not be supported in $S$. The symbol
$\N\mathfrak a$ denotes the absolute norm of an integral ideal.
We use the parameter representatives and reciprocity convention of
L, Definition~4.1. Thus $\chi_u$ is the sextic Hecke character
associated to $u$, and $\chi_{\mathfrak a}(b)$ denotes the
corresponding reciprocal residue-symbol value. The varying
finite-order character has the form
\[
 \xi_u(\mathfrak a)=\vartheta(\mathfrak a)
       \prod_j\chi_{\mathfrak a}(b_j)^{e_j}\chi_u(\mathfrak a).
\]
The $b_j,e_j$ are fixed within the parameter sum. The product of the
distinct prime ideals in their displayed support has norm at most
$Z^q$, before cancellation of sixth powers. For an $S$-integer $u$,
write
\[
 |u|_S=\prod_{\mathfrak p\notin S}
              (\N\mathfrak p)^{v_{\mathfrak p}(u)}.
\]
The chosen representatives satisfy $0<|u|_S\ll Z^m$; their finite
unit and class multiplicities are included in the sum. Put $M=m+q$.
Characters are extended by zero at nonunits, and every such zero is
retained throughout. The notation $\operatorname{ind}(\xi_u)$ means
the primitive character inducing this zero-extended character.
Fix two unitary Hecke characters $\omega_1,\omega_2$ of $F$, and put
$\boldsymbol\omega=(\omega_1,\omega_2)$. Let $\Theta$ be a fixed finite
group containing the fixed finite coefficient characters and those
arising from the chosen unit and ray-class representatives.
If $\omega_j=\alpha_j\N^{it_j}$ with $\alpha_j$ finite order, include
$\alpha_j$ in $\Theta$. Define
\[
 S_j(u;X)=X^{-1/2}\sum_{\mathfrak a}
       \omega_j(\mathfrak a)\xi_u(\mathfrak a)
       W_j(\N\mathfrak a/X),\qquad j\in\{1,2\}.
\]
For $P_i=Z^{z_i}$, the prime sums are
\[
 Q_i(u)=P_i^{-1/2}\sum_{\mathfrak p\notin S}
       b_i(\mathfrak p)\xi_u(\mathfrak p)
       W_i(\N\mathfrak p/P_i),\qquad Q=\prod_iQ_i,\quad
       z=\sum_i z_i.
\]
Their underlying prime intervals are disjoint. Each $b_i$ is a fixed
finite linear combination of characters in $\Theta$, as in the cited
coefficient family. All arithmetic coefficients are chosen before
partitioning the parameters by the sizes of these sums. A sufficiently
fine prime partition means that every $z_i\le\eta$ for the specified
$\eta>0$. Each $W_i$ and each ordinary profile is smooth and compactly
supported in a fixed annulus.

We also allow fixed finite twists of each ordinary character, norm
powers absorbed into its profile, simultaneous conjugation, and exchange
of the two ordinary factors. A finite character of growing conductor
produced by a transformation remains in $\xi_u$ and its displayed
support; it is not added to the fixed group $\Theta$.

\begin{theorem}[Mixed moment]\label{thm:mixed}
Let $M>0$. For nonnegative ordinary lengths in bounded aggregate
ranges, every $\eps>0$ admits a sufficiently fine prime partition
such that
\[
 \sum_{\operatorname{ind}(\xi_u)\notin\Theta}
 \mathcal W(u)\,
 |S_1(u;Z^{n_1})S_2(u;Z^{n_2})Q(u)|^2
 \ll Z^{M+\eps}\mathfrak S_J(1+H_{\rm in})^{J'}
 \tag{M}\label{mixed-bound}
\]
whenever
\[
 n_1+n_2+2z\le M.
\]
Here $\mathcal W\ge0$ is a smooth parameter weight from the family
in L, Definition~4.1, supported in the indicated parameter range.
The factor $\mathfrak S_J$ controls finitely many derivatives of that
weight and of the independent coefficient profiles, including the
weighted Fourier norms used to separate coupled profiles. The quantity
$H_{\rm in}$ bounds the norm-twist heights in these profiles; $J'$ is
a finite polynomial-growth exponent. Character zeros and simultaneous
coprimality restrictions are retained. An additional radical ideal may
be fixed within the sum, with norm bounded by a fixed power of $Z$.
At $z=0$, the bound is available
for arbitrary bounded ordinary lengths on the same excluded family.
The prime partition and exponent losses precede the later arithmetic data
and finite factor list. For fixed infinity types, constants, derivative orders and polynomial height
orders may depend on the later fixed arithmetic data.
\end{theorem}

For the application, take $\omega_1=\omega_2=\psi$ and
$n_1=n_2=m$. This gives the detecting fourth moment under the
condition $2m+2z\le M$, as used in Section~3.

We use L's selected operator and complete Gauss estimates in their
stated arbitrary-common-coefficient form. The additional point is that
the character sums produced by their transformations stay within
the mixed family in
\eqref{mixed-bound}. The following exact extraction records the
character values needed for this assertion.

In the next lemma $D,n,R,T$ denote integral ideals,
$\operatorname{rad}R$ is the product of the distinct prime divisors
of $R$, $\mu$ is the ideal M\"obius function, and $\tau(D)$ counts
the ideal divisors of $D$.

\begin{lemma}\label{lem:mixed-extraction}
For fixed unitary characters $\omega_1,\omega_2$, put
\[
 C(n;X,Y)=(XY)^{-1/2}
 \sum_{\mathfrak a\mathfrak b=n}
 \omega_1(\mathfrak a)\omega_2(\mathfrak b)
 W_1(\N\mathfrak a/X)W_2(\N\mathfrak b/Y).
\]
Then, with the indicated extra restriction on the first factor,
\[
 C(Dn;X,Y)=(\N D)^{-1/2}
 \sum_{D_1D_2=D}\omega_1(D_1)\omega_2(D_2)
 C_{(\mathfrak a,D_2)=1}
       (n;X/\N D_1,Y/\N D_2).                         \tag{A}
\]
The extra restriction has the exact expansion
\[
 C_{(\mathfrak a,R)=1}(n;X,Y)
 =\sum_{\substack{T\mid\operatorname{rad}R\\T\mid n}}
 \frac{\mu(T)\omega_1(T)}{\sqrt{\N T}}\,
 C(n/T;X/\N T,Y).                                    \tag{B}
\]
In (B) the quotient has no added coprimality restriction at $T$.
The absolute allocation mass in (A)--(B) is at most
$(\N D)^{-1/2}\tau(D)^2$.
\end{lemma}
\begin{proof}
For $\mathfrak a\mathfrak b=Dn$, choose
$D_1=(\mathfrak a,D)$ and $D_2=D/D_1$. The residual factors multiply
to $n$ and the first is coprime to $D_2$. Conversely that restriction
recovers the chosen gcd. This is a bijection even when $D_1,D_2$ are
not coprime. The central normalization gives $(\N D)^{-1/2}$.
Inclusion--exclusion gives (B), with its displayed inverse-root factor.
Multiplicativity retains any zero values. The divisor bound gives the
stated mass and hence a prescribed small-power loss.

For positive scales with $X_1X_2=Y_1Y_2$, the comparison is the
difference
\[
 C(n;X_1,X_2)-C(n;Y_1,Y_2).
\]
We refer to the pairs $(X_1,X_2)$ and $(Y_1,Y_2)$ as its two
comparison rectangles. Make the same allocations in both.
Their total scales remain equal after division by $D$ and $T$,
and the same character scalar multiplies both coefficients. For a product
also containing prime sums, apply successive gcd extraction in the
fixed order of its factors. Extracting a nonunit ideal from a prime
factor fixes that prime or gives zero. The number
of allocations is divisor-bounded for a fixed factor list.
\end{proof}

\begin{lemma}\label{lem:mixed-exceptional}
Let $\lambda_0$ be a fixed unitary character which is not a norm
character, and let $\lambda=\lambda_0\N^{it}$. For every fixed common
radical $R$, every $X>0$, and a smooth compactly supported $W$,
\[
 \left|X^{-1/2}\sum_{(\mathfrak a,R)=1}
       \lambda(\mathfrak a)W(\N\mathfrak a/X)\right|
 \ll X^{-1/2}(\N R)^\eps p_J(W)(1+|t|)^A.             \tag{C}
\]
Consequently, if at least one of two fixed characters is non-norm,
an equal-product difference of four scales, all at least $Z^a$ and
with common product $T$, has the same normalized bound
$Z^\eps T^{1/2}Z^{-a}$ as Hu's centered exceptional estimate, with
the corresponding profile and height factors.
\end{lemma}
\begin{proof}
The unmasked \emph{unnormalized} sum is $O(p_J(W)(1+|t|)^A)$ for
every positive scale. For scale at least one, move its Mellin integral
to $\re s=-1$ using the entire fixed-character $L$-function. For smaller
scale, use direct ideal counting; sufficiently small annuli are empty.
In the exact divisor expansion each term is therefore bounded by
$X^{-1/2}$, times its profile and height factor. There are divisor-many
terms. This proves (C), including every shortened scale $X/\N D<1$.

In the product of two unnormalized sums, the non-norm factor is bounded
as just proved and the other by its absolute ideal count. Each rectangle
is therefore bounded by its larger scale, times the same small-power
and height factors. That scale is at most $TZ^{-a}$. Divide by
$\sqrt T$ and apply the triangle inequality to the two rectangles.
There is no double residue to cancel. This estimate supplies the
original length saving only; all common-divisor and exceptional-count
costs remain in the argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
We check that the coefficient identities and exceptional estimates
needed in Liu's finite induction remain valid with the two twists.
Once this is established, the length inequalities in that induction
are unchanged. A final removal of a short product of prime sums gives
the full coefficient-two range.

First suppose both backgrounds are finite order times global norm
powers. Write $\omega_j=\alpha_j\N^{it_j}$ and absorb each normalized
norm power into its own profile. The resulting factors outside the sums have modulus one in
the positive product, and the two finite coefficient characters belong
to $\Theta$. L, Theorem~4.9 applies to this positive product with its
fixed finite coefficient family. This treats the case before forming
any signed comparison; different norm powers would not in general
have the same outside phase on two equal-product rectangles.

We may therefore suppose that at least one background is not finite
order times a global norm power. Every finite twist of that background,
and its conjugate, is non-norm. No condition on the quotient
$\omega_2/\omega_1$ is needed.

\paragraph{Character sums produced by the transformations.}
The unmarked bound follows by Cauchy's inequality from the two separate
zero-prime fourth moments of H, Theorem~4.2. The $\Theta$ exclusion
prevents a finite-times-norm background from becoming principal after
norm reduction; a genuinely non-norm background cannot become
principal under any finite moving twist.
Reflection uses the fixed-type Hecke functional equation
on the actual ordinary character. Its conductor differs from that of
$\xi_u$ by fixed factors only, after the background ramification has
been put in $S$. Whole-factor conjugation is used only in positive
products. Every centered difference retains its full complex
coefficient through both finite transforms. In particular, outside unit
phases from different norm modes are kept in their respective
rectangles; they are not assumed to coincide.

Expand a product into its two ordinary ideal variables and its ordered
prime variables. The two Poisson transformations act on the
varying parameter or its dual frequency. Their Gauss and correlation identities
depend on the total column ideal, so they hold coefficientwise with
the mixed coefficient $C$. Lemma~\ref{lem:mixed-extraction} reopens every
common-divisor extraction and its shortened profiles. A fixed finite
coefficient character factors on the ordered product and twists the
two backgrounds separately. A varying finite character instead updates
$\xi_u$, with its support still included in the exponent $q$.
Simultaneous conjugation and interchanging the two factors preserve the
mixed class.

The same check is required before auxiliary-prime averaging. Fix the
coefficient $B(n)$, including any difference of comparison sums
and its Fourier mode, before choosing the auxiliary prime. The finite
Gauss identity is applied termwise to
$\sum_n B(n)\mathcal G(n,h)$, with its original normalization, and
then summed with this same $B$. Here $\mathcal G(n,h)$ is the
Gauss kernel in L, Section~4.1. The coefficient polynomial in its
main term is independent of the auxiliary prime. In the three error
valuations $i=1,6,7$,
allocate its ordinary power as $j_1+j_2=i$. The additional scalar is
$\omega_1(\mathfrak p)^{j_1}\omega_2(\mathfrak p)^{j_2}$, with the
one-sided restriction in (A) still present. In particular, a sixth
power of either unitary character is retained. Its modulus costs no new
prime power. The original Gauss--Ramanujan factors, nonunit terms,
fifth-power corrections and normalized pool mass are unchanged.
Original prime positions retain their own coefficients.

The other estimates involving these coefficients are L's selected
operator, Theorem~3.10, and complete Gauss mean, Lemma~4.5.
They admit arbitrary common ideal
coefficients. The mixed convolution has the same divisor square-mass
bound as the original one, including its centered difference, so both
estimates apply. When the remaining free parameter has very short
range, L, Proposition~4.6 applies with its full normalization.
At an exceptional finite inducing character, one
ordinary factor is still a non-norm fixed character, even if the backgrounds agree. Apply
Lemma~\ref{lem:mixed-exceptional} with the actual four lengths.
The valuation exponents and common-support factors in the exceptional
calculation of L, Proposition~4.8 are unchanged.

The estimate must include parameters with sixth-power factors,
as well as sixth-power-free parameters. Write such a parameter as
$\mathfrak c^6\mathfrak v$.
The common deletion at $\mathfrak c$ is expanded by (B), with its
inverse-root mass, and the no-prime comparison uses the \emph{same}
two shortened mixed factors just bounded above. Put
$s=\log_Z\N\mathfrak c$, $u=m-6s$, $d=n_1+n_2$ and $A=d+z$.
Here $K$ is the exponent parameter in L's selected operator, with
$1/2<K\le p_0<3/4$; $p_0$ is the pointwise exponent for the
squared prime product.
The exponents before optimizing $s$ are
\[
 s+Kz+\min\{\max(d,(1-K)u+Kd),u+q\}
\]
for a whole-product amplitude, and
\[
 s+\min\{\max(A,(1-K)u+KA),u+q+p_0z\}
\]
when only a proper block is large and $|Q|^2\ll Z^{p_0z+\eps}$.
The inequalities $5/6-K>0$ and
$\min(d,u+q)-u/6\le5d/6+q/6$ give respectively the exponent bounds
\[
 \max\{(1-K)m+KA,M/6+5A/6\},\qquad
 \max\{(1-K)m+KA,M/6+5A/6+p_0z/6\}.
\]
The second bound retains the extra $p_0z/6$ term. Both bounds use
the two-factor unmarked mean already proved above.

\paragraph{The finite moment inductions.}
Write $\mathcal G_{\boldsymbol\omega}(B,L)$ for the mixed assertion with condition
$n_1+n_2+Lz\le BM$, without a prime-width cap. The preceding identities
show that the character sums in L's two finite inductions stay in
this class. These are Proposition~4.3 and Proposition~4.8 of L.
We record their determining length inequalities.
For $1/2<k\le1001/2000$, set $p_k=6k$. The reflected comparison
has total width at most $3M/2-A+2z+o(1)$, where
$A=n_1+n_2+z$. Its gap below the uncentered region is
\[
                   \gamma_k=\frac{2k-1}{2(6k-1)}>0.
\]
After the two transformations, the new parameters have available
exponent $M'+\Delta'$ and
capacity defect at most $6\Delta'+o(1)$. On a low-amplitude part,
removing whole prime factors costs at most one sixth of this defect,
plus the error of at most one prime interval. When the selected
product has large amplitude, the selected operator gives the exponents
$(1-K)m+KA$ and $M/6+5A/6$, with $K>1/2$.
Thus the same decreasing-width induction proves
$\mathcal G_{\boldsymbol\omega}(1,6k)$. Letting $k$ approach $1/2$ by a
\emph{finite} choice within the requested loss, and removing a complete
short prime product, proves $\mathcal G_{\boldsymbol\omega}(1,3)$.

For a subsequent step from $L_0$ to $L$, the parent is
$\mathcal G_{\boldsymbol\omega}(B,L_0)$. L's marked calculation gives the retained
low-amplitude saving
\[
 \rho=a-\frac{k}{L_0}\{L_0-L+(6B-L_0)a\}>0.
\]
The two high-amplitude conditions are
$K(L-1)>(5K-1)a$ and
$5(L-1)-p_0>(19-p_0)a$, where
$k\le K\le p_0=\kappa_1+\upsilon<3/4$ and
$\kappa_1=0.749774$. Choose an allowance $\upsilon>0$ for amplitude
and height errors within the assigned loss. These inequalities hold
uniformly for $L\ge2$, $a\le1/100$, $K,p_0\le3/4$.
The prime bound with $\kappa_1$ concerns
only the finite prime characters and is supplied by L's finite-order
zero-free result. The complete common-support, nonunit and displayed-
radical inequalities are those of the same marked calculation: the
coefficient identities above change none of their norms or multiplicities.
The previous moment estimate handles small amplitudes, and the selected
operator handles large amplitudes, for the same transformed product.

It remains to reach the coefficient two with its full length range.
Choose $0<\delta\le1/2000$, put
\[
 B=1-\delta,\qquad k=1/2+\delta,\qquad a=1/100,
 \qquad L_*=\frac{6Bk}{1+k},\qquad L_0=3,
\]
and define a finite initial portion of
\[
 L_{j+1}=L_j-\frac a2
                 \left(\frac{1+k}{k}L_j-6B\right).
\]
One has $2<L_*<3\le6Bk$ and
\[
 L_j-L_*=
 \left(1-\frac{a(1+k)}{2k}\right)^j(3-L_*).
\]
Every retention coefficient is
$\rho_j=\frac a2(1+k-6Bk/L_j)>0$.
The preceding finite step therefore proves
$\mathcal G_{\boldsymbol\omega}(B,L_j)$ for each fixed finite $j$.
For every $L>L_*$, a finite choice of $j$ with $L_j<L$ gives
$\mathcal G_{\boldsymbol\omega}(B,L)$ by monotonicity of the length
condition. The choices involve no infinite-depth estimate.

Now put $d=n_1+n_2$ and assume $d+2z\le M$. Choose $\delta$ and a
finite $L>L_*$ sufficiently close to two that
\[
 v_0=\frac{(1-B)M+(L-2)z}{L}
\]
has arbitrarily small exponent loss in the pointwise prime bound,
uniformly in the prescribed
bounded ranges. More precisely, allocate a loss $\eps/4$ to these
removed factors and take $\delta,L$ so that
$\kappa_1v_0<\eps/8$; take the prime partition parameter $\eta$ so that
$\kappa_1\eta<\eps/8$. If $v_0$ is positive, select a
parameter-independent product of complete prime factors of width
$v_0\le v<v_0+\eta$, or exhaust the prime list if its total width
is smaller. A zero requested width needs no removal.
In the nonexhausted case,
\[
 d+L(z-v)\le d+2z-(1-B)M\le BM,
\]
so $\mathcal G_{\boldsymbol\omega}(B,L)$ applies to the remaining
two-factor product. If all prime factors have been removed, the
arbitrary-length unmarked mean applies. Every removed position still
has a finite character. Its squared absolute product is at most
$Z^{\kappa_1v+o(1)}$, with the common test seminorm, by L's fixed
finite-character prime estimate. This fits the allocated loss after
reducing the subsidiary prime and partition errors. Allocate another
$\eps/4$ to the final parent estimate and distribute the remaining
$\eps/2$ through the finite induction and profile separation.
This proves the exact coefficient-two length range without an extra
prime-width restriction.

Choose the losses and prime partition parameter below the minimum of the finitely
many positive width and retention margins, before fixing the later
finite twist and factor list. Choose derivative orders backwards through
this finite induction. The unitary factors alter fixed constants and
polynomial height degrees only. For incoming height above the assigned
small power of $Z$, the original polynomial bound is absorbed by a
larger final height degree, as in L's proof. The common Sobolev measures,
natural zeros and masks therefore retain the stated quantifiers.
This proves \eqref{mixed-bound}.
\end{proof}

\section{The common half-plane for unitary Hecke characters}\label{sec:unitary-return}

The same mixed moment estimates both the finite numerator and the
unitary sum which detects a small denominator. This gives the ordinary
moment inputs of Liu's comparison with no restriction on the target's
order. We use Liu's scalar comparison and verify its analytic hypotheses
for this unitary family.

Put
\[
 B_2=\theta_*=\frac{777-\sqrt{1081}}{852}
       =0.873381966613207519929\ldots.
\]
We prove that $L_K(s,\psi)$ has no zero for $\re s>B_2$, for every
number field $K$ and every continuous unitary Hecke character $\psi$.
The possible norm-character pole is retained.

Over an auxiliary field $F\supset\mu_{12}$, H's exact local
factorization is
\begin{equation}\label{quotient}
 \mathscr F_{u,\psi}(s,w,z)
 =\zeta_F^S(6z)\frac{L_F^S(w,\chi_u)}{L_F^S(s,\psi\bar\chi_u)}
                    H_{u,\psi}(s,w,z).
\end{equation}
The superscript $S$ omits the Euler factors at the common fixed
excluded places. In particular the numerator character $\chi_u$
is finite order even when $\psi$ is not.
Let $I_{\psi,\mathrm{mod}}(Z)$ be the corrected theta sum of H,
Section~6, including the local correction terms specified there.
For its $J_0$ prime windows $W_i$, set
\[
 \Sigma_i(Z)=\sum_{\mathfrak p\notin S}
 W_i(\N\mathfrak p/P_i)(\N\mathfrak p)^{-5/6},\qquad
 P_i=Z^{\ell_i},\quad\sum_i\ell_i=\ell,
\]
\[
 \mathcal N(Z)=Z^{-\ell/6}\prod_i\Sigma_i(Z),\qquad
 J_\psi(Z)=\frac{(-1)^{J_0}I_{\psi,\mathrm{mod}}(Z)}
                   {c_\psi\mathcal N(Z)}.
\]
Here $c_\psi\ne0$ is H's principal residue scalar. The positive
normalizer satisfies $\mathcal N(Z)\asymp(\log Z)^{-J_0}$.
For the imbalance $b$ chosen below, the principal Mellin term is
\begin{equation}\label{mainterm}
 f_\psi(Z)=\frac1{2\pi i}\int_{(2)}
 Z^{s-(4+b)/6}e^{(s-5/6)^2}
       \frac{H_\psi^S(s)}{L_F^S(s,\psi)}\,ds.
\end{equation}
The same $S$ occurs in the probe, its principal term, and every
comparison. These are the functions to which the estimates
below apply.

\paragraph{The two ordinary moment applications.}
At a fixed frequency scale $U$, let $\xi_u$ be the varying finite
character and write an ordinary detecting sum as
\[
 S_m(u)=U^{-m/2}\sum_{\mathfrak a}
       \psi(\mathfrak a)\xi_u(\mathfrak a)
       W(\N\mathfrak a/U^m).
\]
The prime sums in the theta identity carry $\xi_u$ with their fixed finite
coefficient characters: in H's paired notation their relative
coefficient is $\psi(\mathfrak p)^{-1}b_i(\mathfrak p)$.
Thus the character in each prime sum remains finite order.
Theorem~\ref{thm:mixed}, with the ordered pair $(\psi,\psi)$, gives
\begin{equation}\label{unitary:plain}
 \sum_u |S_m(u)|^4|Q(u)|^2
 \ll U^{1+\eps}(1+H)^C,
 \qquad 2m+2z\le1,
\end{equation}
where $z$ is the total selected prime width and all original natural
zeros and common masks remain. With the pair $(1,1)$ the same theorem
estimates the finite numerator. Whole-factor conjugation, with the
profile conjugated as well, gives the needed opposite orientations
inside these positive products.

These statements are used with independent profiles, including the
finitely many derivatives of the detector parameters. First enclose
those parameters in their common smooth box; apply the tensor Sobolev
bound of L, Proposition~6.1, inside the parameter sum; then evaluate
the detecting witness. Each derivative term still has two ordinary
factors with fixed arithmetic coefficients. As in H, the exceptional
finite inducing characters among sixth-power-free frequencies have
bounded norm and are treated separately in the small-parameter range.

The reference moments used in the comparison have a larger prime-length
coefficient than two. Set
\[
 \kappa_1=\frac{374887}{500000},\qquad p_1=6\kappa_1>2.
\]
Every ordinary moment with capacity $n_1+n_2+p_1z\le M$ follows by
weakening Theorem~\ref{thm:mixed}. The pointwise bound with $\kappa_1$ concerns only
finite prime characters and follows from L's finite-order zero-free
input. The marked inverse moments are supplied independently by H,
Theorem~4.1, which has no $\kappa$ parameter, in the
unchanged ranges
\[
 r+2z<1,\qquad 2r+8z<3.
\]
Their coefficients may contain the actual fixed unitary background.
The unmarked long inverse estimate is unchanged as well.

\paragraph{Counting the detecting parameters.}
Use the amplitude classes of L, Proposition~6.1. Here $a$ is the
real part of the denominator contour. On a nonzero size class write
$|Q_i(u)|=P_i^{\gamma_i+o(1)}$ and let
$g=\ell^{-1}\sum_i\ell_i\gamma_i$ be their weighted amplitude
exponent; factors replaced by local errors have $\gamma_i=0$.
Put $\delta=2a-1$ and $x=g/\delta$, so $0\le x\le1/2$ in
these classes. The main comparison uses L's rectangle
\[
 \mathcal D=[11/50,13/20]\times[6/25,1/2].
\]
The inverse and ordinary witnesses, with the chosen small error allowances,
have lengths $r,m$
with $r\le t+o(1)$, $r+m\ge t-o(1)$ and $m\le1/2+o(1)$;
their squared magnitudes are at least
$U^{\delta r-o(1)}$ and $U^{\delta m-o(1)}$.
On $\mathcal D$, take the single cutoff
\[
 A=5/6-\delta,\qquad
 m_d=\frac{5/6-\delta x}{5/2-\delta-2\delta x},\qquad
 r_d=2m_d,\qquad t_d=3m_d,
\]
and put
\begin{equation}\label{unitary:count}
 F_d=x+2(1-x)m_d,\qquad
 R_d=1-\delta F_d=\frac16+A t_d.
\end{equation}
The short inverse saving is $x+(1-x)r$; the ordinary saving from
\eqref{unitary:plain} is $x+2(1-x)m$. They agree at $r_d,m_d$.
Every actual short witness has either $r\ge r_d-o(1)$ or
$m\ge m_d-o(1)$. For $r\ge1$, the long inverse count is at most
$1/6+A t_d+o(1)$. Near $r=1$ or $m=1/2$, the unmarked moments give
the stronger count $1-\delta<R_d$. This proves the count
$U^{R_d+\eps}(1+H)^C$. The crossing lengths are thresholds for this
case division; the witnesses retain their own lengths.

The range checks in L, Lemma~6.2 and Proposition~6.4 give
$0.35<m_d<0.49$, $0.6<r_d<1$ and $1<t_d<1.5$.
The needed widths $(1-r_d)/2<0.20$ and $(1-2m_d)/2<0.15$
fit inside the available prime width $\mathscr L=21/100$.
Decrease widths within the strict margins and select complete prime
factors in decreasing amplitude order. The error of at most one prime
interval and the detector tolerances fit within the reserved loss.
The complementary rectangles use L's $R_s$ from equation~(6.20),
whose ordinary input at $p_1$ was justified above.

\paragraph{The numerator and the complete comparison.}
For a candidate $B>B_2$, put
\[
 \ell=\frac{11}{3}-4B,\quad
 l_x=\frac{1-b-\ell}{2},\quad l_y=\frac{1+b-\ell}{2},\quad
 h=\frac{1+b+3\ell}{2},\quad T_0=2l_y-h.
\]
Here $T_0$ is a length expression, distinct from an analytic height.
Let $C_0=-1/4+b/6+5\ell/4$ and $\theta_0=\delta x/p_1$.
L's reference exponent and new numerator gain are
\[
 E(R)=C_0+\frac\delta2+\delta x
       \left(\ell+\frac{h/2-l_y}{p_1}\right)
       -\frac{3h(1-R)}4,
 \qquad
 G_N=\frac{\delta x}{10}\left(\frac52-\frac5{p_1}\right)T_0.
\]
The finite numerator in \eqref{quotient} is unchanged.
Move its complete holomorphic factor before taking absolute values,
retain both approximate-functional-equation halves and their scalar
factors, and apply the finite instance of Theorem~\ref{thm:mixed}.
On $0.30\le m\le0.47$, the selected width is $(1-2m)/2\le0.20$.
The worst numerator length is $m_0=1-l_y/h$; the contour chooses
$0$ on its left and $\delta/2$ on its right. This gives $G_N$.
For shorter or longer blocks use the reference of L, Lemma~6.3,
and the remaining three tests in equation~(6.26).
In particular, the longer range uses its fixed $m=0.47$ endpoint
before the arbitrary-length unmarked theorem; it does not apply a
selected moment to unbounded lengths.

Only the main rectangle needs the improved numerator contour.
There $\delta\le13/20$, exactly the range of L, Lemma~5.2.
The complementary reference uses $\theta_0<1/10$.
Local errors are expanded before this finite moment application.
At an error position set its prime amplitude to zero, retain its
original character zero and conductor decrease, and use H's complete
ramified table. Strict errors pay their extra prime power through the
same functional equation. All target values in those correction
factors have modulus one, so the same estimates include all the error
prime sums and the unitary coefficients.

For the direct estimate, apply the norm-form argument of N,
Proposition~13.4 to H's fixed-type unitary probe. The separated theta
coefficients carry the unitary target only as bounded phases; the
hybrid norm estimate permits these coefficients. The additive Gram
factor has coefficient one and contains no target character. Thus the
actual dual lengths and norms remain those of the source estimate.
Writing $M_0=l_x+l_y=1-\ell$, its empty-subset majorant is
\[
 \frac56+\frac{l_x}{6}-\frac\ell6+G+\frac{k}{2},\qquad
 G=\max(0,b/12,b-l_y/2),\quad
 k=\max\left(0,\frac{1+3\ell-2M_0}{4},M_0+\ell-1,
                    \frac{3\ell-1}{2}\right).
\]
The verified geometry gives $\ell<1/5$ and $l_y>11b/6$, so $k=0$,
$G=b/12$, and this majorant is $11/12-\ell/4=B$.
Every nonempty original full-index subset of width $d$ decreases it
by at least $3d/8$, as in that proposition. This is the direct
theta norm estimate, separate from the ordinary moment above.

These are precisely the analytic hypotheses used by L,
Propositions~6.4 and~6.6 and Lemma~6.5. The latter retains the direct
and Gram estimate, the full frequency-scale slopes, small
amplitudes, smallest size classes, small and large parameter ranges,
available prime widths and reference lengths. Their real inequalities
are independent of the fixed unitary
phases. For the principal contours L, Lemma~7.1 explicitly allows
unitary target phases on
\[
 \re s\ge0.87,\qquad \re w\ge0.95,\qquad \re z\ge0.165.
\]
Its local polynomial gives $H_p-1=O((\N p)^{-1.81})$ and
$G_p/H_p=-1+O((\N p)^{-0.87})$ uniformly there. Hence the same
principal savings $l_y/20$, $h/600$ and
$0.435\min_i\ell_i$ remain after enlarging the common fixed $S$.
For a concrete strict comparison one may take
\[
 B=0.8733821,\qquad b=0.0999562982,
\]
where both decimals denote exact rational numbers and the other lengths
are determined by the preceding formulas.
L, Proposition~6.6 supplies all strict real inequalities for these
parameters. To reach the exact open half-plane, use
\[
 b=b_2=-\frac{11}{71}+\frac{595\sqrt{1081}}{76751}.
\]
L, Lemma~6.7 and Proposition~6.8 show that the only vanishing
comparison margin at $B_2$ is $G_N-E(R_d)$, with a unique double
contact at $\delta=(61-\sqrt{1081})/66$, $x=1/2$.
Its derivative with respect to $B$ is uniformly positive.
All other margins remain strictly positive. Consequently every fixed
$B>B_2$ sufficiently close to $B_2$ gives a strict full comparison.
The choices need not be uniform as $B\downarrow B_2$.

\paragraph{All heights and the Hecke conclusion.}
Work first over $F\supset\mu_{12}$ and fix one unitary character
$\omega$. Use H's same family
\[
 \mathcal F_\omega=
 \{\vartheta\omega^j\N_F^{it}:\ j\in\{-1,0,1\},\quad
       \vartheta\text{ finite order},\ t\in\mathbb R\},
\]
and let $B_*$ be the supremum of its nontrivial zero real parts,
with $1/2$ included. H gives $B_*\le7/8$. If $B_*>B_2$, choose a
fixed admissible $B$ with $B_2<B<B_*$. The family contains every
live denominator, reflected target and finite twist in the argument.
The finite numerator remains in its finite-order subfamily.

Choose the numerical margins, finite moment depths and prime partition,
and fix one finite list of positive widths $(\ell_i)$ with total
$\ell$ and every width smaller than the partition bound, before the later target
and finite twist. The positive number $\min_i\ell_i$ and its principal
saving are then common to this family. Then fix the arithmetic
data and profiles, choose derivative orders backwards through the
finite proofs, and obtain the polynomial height degrees. The common
loss can be taken smaller than the strict comparison margin and
$B_*-B$. H's contour and tail argument then gives, for some common
$\eta>0$ and every fixed target $\psi\in\mathcal F_\omega$,
\[
 |J_\psi(Z)|\ll_{\psi,\eps} Z^{C(B)+\eps},\qquad
 |J_\psi(Z)-f_\psi(Z)|\ll_\psi Z^{C(B_*)-\eta},
 \qquad C(s)=s-(4+b)/6.
\]
Indeed a pretruncation error has the form
$Z^{C(B_*)-2\eta}(1+H)^{A_\psi}+Z^{D_\psi}H^{-N}$;
choose $H=Z^{t_\psi}$ with $t_\psi A_\psi<\eta/2$ and then
$N$ large. The target-dependent constants and choices do not change
the common positive saving.

The Mellin identity for $f_\psi$ is the nonvanishing numerator
$e^{(s-5/6)^2}H_\psi^S(s)$ divided by $L_F^S(s,\psi)$.
The two estimates continue this quotient holomorphically to
$\re s>\max(B,B_*-\eta)$. The principal numerator is nonzero
there by H, Lemma~6.1 (or the preceding phase-uniform principal box).
This gives a common zero bound strictly below $B_*$, a contradiction.
Thus $B_*\le B_2$.

For general $K$, descend from $K(\zeta_{12})$ using H's abelian
factorization. Away from norm-character poles its Hecke factors are
holomorphic and nonzero. At $1+it$ at most one factor has the simple
norm-character pole, matching the upstairs simple pole, so no zero can
be concealed there. This proves the asserted Hecke half-plane over
every number field, including all heights.

\section{Unitary Weil representations}\label{sec:weil}

Let $r$ be a finite-dimensional continuous unitary
representation of $W_K$. The unitary Brauer induction and local-factor identities in H,
Section~9.1 give finite extensions $E_j/K$, unitary Hecke characters
$\psi_j$ of $E_j$, and integers $n_j$ such that
\[
                 L_K(s,r)=\prod_j L_{E_j}(s,\psi_j)^{n_j}.
\]
Some $n_j$ may be negative, so this expression can be a quotient.
The Hecke result applies over every $E_j$ with the same $\theta_*$.
Away from the possible poles $1+it$, each factor and its reciprocal
is holomorphic and nonzero in $\re s>\theta_*$.

It remains to check those possible poles. A Hecke factor has a simple
pole at $1+it$ exactly when $\psi_j=\nu_{E_j,t}$. As in H,
Section~9.2, Frobenius reciprocity therefore gives
\[
 \operatorname{ord}_{1+it}L_K(s,r)
 =-\sum_j n_j\mathbf1_{\{\psi_j=\nu_{E_j,t}\}}
 =-m_t(r)\le0.
\]
Here positive order would mean a zero, and negative order means a pole.
Thus the quotient has precisely the stated poles and no zeros there.
Finally, the omitted Euler factors are products of
$1-\alpha(\N\mathfrak p)^{-s}$ with $|\alpha|=1$, by unitarity.
They cannot vanish for $\re s>0$. This proves
Theorem~\ref{thm:main}, with the same bound in every finite dimension.

\paragraph{Computational material.}
The ancillary files contain exact certificates for the scalar
inequalities used in Section~3 and independent verifiers of the saved
bounds. Symbolic scripts regenerate the certificates, including the
rational enclosure at the algebraic boundary. These computations
concern the scalar comparison; they do not verify the analytic
estimates on which it depends.

\end{document}